\documentclass[12pt,letterpaper]{amsart}
\usepackage[left=3cm,right=3cm,top=2cm,bottom=2cm]{geometry}
\usepackage{amssymb}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\U}{\mathcal U}
\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\J}{\mathcal J}
\newcommand{\D}{\mathcal D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ev}{N_{\rm even}}
\newcommand{\od}{N_{\rm odd}}

\newcommand{\Frob}{\mathop{\rm Frob}}
\newcommand{\ord}{\mathop{\rm ord}}
\newcommand{\Li}{\mathop{\rm Li}}
\newcommand{\ff}{\mathfrak m}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\e}{\varepsilon}
\allowdisplaybreaks[2]
\begin{document}
\title{On the parity of the partition function}
\author{Qi-Yang Zheng}
\begin{abstract}
Let $p(n)$ denote the number of partitions of $n$. In this paper
we prove that the numbers of even and odd values of $p(n)$ for
$0\le n\le X$ are $\gg_{\varepsilon}X^{(9+\sqrt6)/15-\varepsilon}$
and $\gg X^{3/4}/(\log X\sqrt{\log\log X})$, respectively.
We also obtain a lower bound for the number of integers $n$ for
which $p(n)$ and $p(25n-1)$ have different parities.
\end{abstract}
\maketitle

\section{Introduction}

A partition of a positive integer $n$ is a non-increasing sequence of
positive integers whose sum is $n$. The number of partitions of $n$ is
denoted by $p(n)$. We agree that $p(0)=1$ and $p(n)=0$ if $n$ is
not a nonnegative integer. The generating function of $p(n)$ is
\[
 \sum_{n=0}^{\infty}p(n)q^n=\prod_{n=1}^{\infty}\frac{1}{1-q^n}.
\]
Let $\ev(X)$ and $\od(X)$ denote the numbers of integers $0\le n\le X$
for which $p(n)$ is even and odd, respectively. In 1967, Parkin and
Shanks \cite{PS} conjectured that
\[
 \ev(X)\sim\od(X)\sim\frac X2.
\]
In Appendix A of the paper of Ono and Swaminathan \cite{OS}, the
author proved that $\od(X)\gg\sqrt X$. Recently, Wang
\cite[Theorem 1.1]{W} proved that
\begin{equation}\label{wang}
 \min\{\ev(X),\od(X)\}\gg
 \frac{X^{3/4}}{\log X\log\log X}.
\end{equation}

In this paper we improve the lower bounds in \eqref{wang}. Our first
result is as follows.

\begin{theorem}\label{even}
There is an absolute constant $c>0$ such that
\[
 \ev(X)\gg X^{(9+\sqrt6)/15}
              \exp\big(-c\sqrt{\log X\log\log X}\big).
\]
In particular, $\ev(X)\gg X^{19/25}$.
\end{theorem}

We next consider two partition numbers $p(n)$ and $p(25n-1)$.
For example, $p(2)=2$ and $p(49)=173525$ have different parities.
We note that
\[
 24(25n-1)-1=25(24n-1).
\]
This leads us to consider the following more general problem. For
$(b,6)=1$, put
\[
 n_b=b^2n-\frac{b^2-1}{24},\qquad
 V(X)=\frac{X^{3/4}}{\log X\sqrt{\log\log X}}.
\]
Clearly, $n_b$ is an integer since $b^2\equiv1\pmod {24}$.

\begin{theorem}\label{odd}
Let $\B$ be a nonempty finite set of positive integers relatively
prime to $6$. Let $S$ be the set of prime divisors of
$\prod_{b\in\B}b$. Then there are $\gg_{\B}V(X)$ positive integers $n$
such that $n_b\le X$ for all $b\in\B$ and
\begin{equation}\label{mainodd}
 \sum_{b\in\B}p(n_b)\equiv1\pmod2,\qquad
 \leg{24n-1}{r}=-\leg{-1}{r}\quad(r\in S).
\end{equation}
\end{theorem}

Taking $\B=\{1\}$ and $\{1,5\}$, respectively, we have the following
corollary.

\begin{corollary}\label{pair}
We have
\[
 \od(X)\gg \frac{X^{3/4}}{\log X\sqrt{\log\log X}}.
\]
Moreover,
\[
 \#\left\{1\le n\le\frac{X+1}{25}:
   \leg{24n-1}{5}=-1,\quad
   p(n)\not\equiv p(25n-1)\pmod2\right\}\gg V(X).
\]
\end{corollary}

In fact, the pairs in Corollary~\ref{pair} are disjoint. More generally,
if $w=24n-1$, then $(w,\prod_{r\in S}r)=1$ and $24n_b-1=b^2w$.
Hence $n_b$ determines both $b$ and $n$ for the integers counted in
Theorem~\ref{odd}.

Another consequence of Theorem~\ref{odd} is that the sequences
\[
 \big(p(b^2n-(b^2-1)/24)\bmod2\big)_{n\ge1},\qquad b\in\U,
\]
where $\U$ denotes the positive integers relatively prime to $6$,
are linearly independent over $\F_2$ even after deleting any fixed
number of initial terms. In fact any nonempty finite sum has
infinitely many nonzero terms.

The proofs of Theorems~\ref{even} and \ref{odd} have a common starting
point. We extend a formula of Wang to composite indices. To prove
Theorem~\ref{even}, we compare the ranks of two matrices over a field of
characteristic $2$. To prove Theorem~\ref{odd}, we use the action of
Hecke operators on the powers of a theta series studied by Monsky
\cite{M}. Finally, we give some applications of a formula of Ono
\cite{O} to the parity of $p((Dm^2+1)/24)$.

\section{Preliminaries}

By Euler's pentagonal number
theorem, we have in $\F_2((q))$
\[
 C=C(q)=\sum_{u\in\U}q^{u^2}=q\prod_{n=1}^\infty(1-q^{24n}),\qquad
 M=M(q)=\frac1C=\sum_{n=0}^\infty p(n)q^{24n-1}.
\]
Put $c_j(d)=[q^d]C^j$ and $A(w)=[q^w]M$. In particular, $c_j(d)=0$
unless $d\equiv j\pmod {24}$. For $d>0$, let $P_d$ be the Faber
polynomial of $M$ defined by
\[
 P_d(M)=q^{-d}+\sum_{t>0}B(d,t)q^t.
\]
By Lemma 2.1 and (2.11) of Wang \cite{W}, we have
\begin{equation}\label{faber}
 B(d,t)=B(t,d),\qquad P_d(M)=\sum_{j=1}^dc_j(d)C^{-j}.
\end{equation}

For a Laurent series $f=\sum a(n)q^n$, define
\[
 U_\ell f=\sum a(\ell n)q^n,\qquad V_\ell f=f(q^\ell).
\]
For primes $\ell>3$ we use the following notation in characteristic $2$,
\begin{equation}\label{hecke}
 T_{\ell^j}=\sum_{i=0}^j V_\ell^iU_\ell^{j-i},\qquad
 T_d=\prod_{\ell^j\parallel d}T_{\ell^j}\quad ((d,6)=1).
\end{equation}
In particular $T_1=I$. Since $U_\ell V_\ell=I$, we have
$T_\ell T_{\ell^j}=T_{\ell^{j+1}}+T_{\ell^{j-1}}$ for $j\ge1$.

\begin{lemma}\label{composite}
If $(d,6)=1$ and $d,t$ are positive integers, then
\begin{equation}\label{Bdt}
 B(d,t)=\sum_{e\mid(d,t)}A(dt/e^2).
\end{equation}
\end{lemma}

\begin{proof}
Let $q=\exp(2\pi iz)$ and
\[
 H(z)=\frac{E_4(3z)}{\eta(3z)^8},\qquad
 J_b=P_{b,H}(H)=q^{-b}+O(q),
\]
where $P_{b,H}$ is the Faber polynomial of $H$. By the proof of
Lemma 2.2 in \cite{W}, $H$ is a modular function on $\Gamma_0(9)$,
holomorphic in the upper half-plane, and
\[
 H(-1/(9z))=H(z),\qquad H(z+1/3)=\exp(-2\pi i/3)H(z).
\]
It follows from the uniqueness of the Faber polynomial that $J_b$ is
invariant under the Fricke involution and all its exponents are
congruent to $-b$ modulo $3$.

For any prime $\ell>3$, we claim that
\begin{equation}\label{rep}
 (V_\ell+\ell U_\ell)J_b=J_{\ell b}+\ell J_{b/\ell},
\end{equation}
where $J_{b/\ell}=0$ if $\ell\nmid b$. In fact, the operator on the
left hand side is $\ell$ times the Hecke operator of weight $0$, which
commutes with the Fricke involution. Since $\ell^2\equiv1\pmod3$,
all exponents on both sides are congruent to $-\ell b$ modulo $3$.
Their difference is $O(q)$ at $\infty$. It is holomorphic at $0$
by the Fricke involution, and at $1/3$ and $2/3$ by translation.
These are all the cusps of $\Gamma_0(9)$. Thus the difference is zero.

Since $H\equiv M\pmod2$, reducing \eqref{rep} modulo $2$ and using
\eqref{hecke} successively, we obtain $P_d(M)=T_dM$. Comparing the
coefficients of $q^t$ gives \eqref{Bdt}.
\end{proof}

For a power $a$ of $2$, let
\[
 K_a(d,s)=\sum_{j=1}^{a-1}c_j(d)c_{a-j}(s),\qquad
 \gamma_a(d,s)=
 \begin{cases}1,&d+s=au^2\text{ for some }u\in\U,\\
 0,&\text{otherwise}.\end{cases}
\]
Here and below, a summation over $u$ is restricted to $u\in\U$.

\begin{lemma}\label{master}
For all positive integers $d$ and $s$, we have
\begin{equation}\label{identity}
 \sum_{au^2<s}B(d,s-au^2)+\sum_{au^2<d}B(s,d-au^2)
       =K_a(d,s)+\gamma_a(d,s).
\end{equation}
\end{lemma}
\begin{proof}
Since $C^a=\sum_{u\in\U}q^{au^2}$, the expression
\[
 C^aP_d(M)-\sum_{au^2<d}P_{d-au^2}(M)
\]
has no negative powers of $q$. By \eqref{faber} it is a Laurent
polynomial in $C$. As $C=q+O(q^{25})$, it has no negative powers of
$C$ either. Its terms of positive degree in $C$ are
$\sum_{1\le j<a}c_j(d)C^{a-j}$. Comparing the coefficients of $q^s$
and using \eqref{faber}, we obtain \eqref{identity}. Here the term
$\gamma_a(d,s)$ comes from $q^{-d}C^a$.
\end{proof}

\section{Proof of Theorem \ref{even}}

We first recall a result of Cao, Qi and Wang \cite[Section 3, (8)]{CQW}.
Let $Q$ be an odd prime, $G=\F_Q^b$, $N=Q^b$ and $\omega$ a primitive
$Q$-th root of unity in $\overline{\F}_2$. The character table of $G$ is
\[
 F=(\omega^{x\cdot y})_{x,y\in G}.
\]
If we change $s$ entries of $F$ to obtain a matrix of rank at most
$N^\rho$, then, for $m=\log_2 N\ge100$ and $0\le\rho\le1$,
\begin{equation}\label{cqw}
 \log_2\frac{\max\{N,s\}}{N}\ge
 m\sqrt{1-\rho^2}-\sqrt{8\sqrt2\,m}.
\end{equation}
Here we use the character table version of their result on p.~11.
Indeed, $N$ is odd and $\overline{\F}_2$ contains $\omega$.

Throughout this section let $0<r<4/5$ be fixed. Put
\[
 \nu=1-\sqrt{1-r^2},\qquad L=\log Y,\qquad
 T=\sqrt{L\log L}.
\]
Choose a prime $e^T<Q<2e^T$ and let
\begin{equation}\label{digits}
 B=Q^2\lceil L^5\rceil,\qquad
 b=\left\lfloor\frac{L-10\log Q}{r\log Q+2\log B}\right\rfloor.
\end{equation}
Thus $b\to\infty$ and
\begin{equation}\label{size}
 \log N=\frac{L}{4+r}+O(T),\qquad N^rB^{2b}\le YQ^{-10}.
\end{equation}
Indeed, the error in estimating $\log N$ is
$O(\log Q+L\log L/\log Q)=O(T)$.
We write $Q^{O(1)}$ for an upper bound by a fixed power of $Q$,
and $Q^{-O(1)}$ in a lower bound has the corresponding meaning.
The constants in this section may depend on $r$.

\begin{lemma}\label{interval}
Let $A_0,B_0\subset G$ with $|A_0|,|B_0|\ge NQ^{-4}$. Let $f$ be
the characteristic function of a nonempty proper interval of
consecutive residues modulo $Q$. If a matrix over $\overline{\F}_2$
of rank at most $2N^r$ differs from
\[
 (f(x\cdot y))_{x\in A_0,\,y\in B_0}
\]
in $E$ entries, then $E\ge N^{2-\nu}Q^{-O(1)}$.
\end{lemma}

\begin{proof}
Write $\alpha=|A_0|/N$ and $\beta=|B_0|/N$. Choose
$x,v_1,\ldots,v_{15}$ independently and uniformly from $G$. For
$c\in\F_Q^{15}$ put $v(c)=\sum_i c_i v_i$. Fix
$0\ne\lambda\in\F_Q^{15}$ and $t\in\F_Q$. The $Q^{14}$ random
variables
\[
 x+v(c),\qquad c\cdot\lambda=t,
\]
are uniformly distributed and pairwise independent, since $(1,c)$ and
$(1,c')$ are linearly independent when $c\ne c'$. The number of these
points in $A_0$ has mean $\alpha Q^{14}$ and variance at most
$\alpha Q^{14}$. Hence the probability that none belongs to $A_0$ is
at most $Q^{-14}/\alpha$.

Call $(x,\lambda)$ admissible if $\lambda\ne0$ and for every $t$ one
can choose $c$ with $c\cdot\lambda=t$ and $x+v(c)\in A_0$. Averaging
also over $\lambda$, the proportion of exceptions has expectation at
most $Q^{-15}+Q^{-13}/\alpha=o(\beta)$. The probability that the $v_i$
are linearly independent tends to $1$. Thus we may fix independent
$v_i$ so that the proportion of exceptions is less than $\beta/2$.

The mapping $y\mapsto\lambda(y)=(v_i\cdot y)_i$ is onto. Consequently
at least $\beta N^2/2$ pairs in $G\times B_0$ have $(x,\lambda(y))$
admissible. For some fixed $\lambda$ the sets
\[
 A_1=\{x:(x,\lambda)\text{ is admissible}\},\quad
 B_1=\{y\in B_0:\lambda(y)=\lambda\}
\]
satisfy $|A_1||B_1|\ge\beta N^2/(2Q^{15})$.

Since $f$ is the characteristic function of an interval of length
strictly between $0$ and $Q$, a geometric sum gives
$u_f=\sum_t\omega^{-t}f(t)\ne0$. For each $x\in A_1$ choose
$c(x,t)$ as above. For $y\in B_1$ we have
\[
 \omega^{x\cdot y}=u_f^{-1}\sum_{t\in\F_Q}
       \omega^{-t} f\big((x+v(c(x,t)))\cdot y\big).
\]
Apply the same row operations to the given matrix. Its rank does not
increase, and there are at most $Q^{15}E$ errors on $A_1\times B_1$.
Indeed, for a fixed input row $x'$ the output row has the form $x'-v(c)$,
with at most $Q^{15}$ choices of $c$.

For a set $A$ of density $\theta>0$ in $G$, at most
$\lceil 2\theta^{-1}\log N\rceil$ translates suffice to cover $G$.
This follows by choosing the translates independently, since the
expected number of uncovered points is less than $1$. Cover the rows
and columns by translates of $A_1$ and $B_1$, respectively, assigning
each point to the first translate containing it. As
\[
 \omega^{(x+u)\cdot(y+v)}
 =\omega^{x\cdot y}\omega^{x\cdot v}\omega^{u\cdot y}\omega^{u\cdot v},
\]
row and column multiplications give an approximation on each resulting
rectangle. Extending each block by zero and adding, we obtain a matrix
of rank at most $N^r Q^{O(1)}$ with at most $Q^{O(1)}E$ errors on $G^2$.
By \eqref{size}, in \eqref{cqw} we can take
$\rho=r+O(\log Q/\log N)$. Since $\sqrt{\log N}\ll\log Q$,
\eqref{cqw} gives
\[
 \log\max\{N,s\}\ge (2-\nu)\log N-O(\log Q)>\log N
\]
for the number $s$ of errors of the new matrix, when $Y$ is large.
As $s\le Q^{O(1)}E$, the lemma follows.
\end{proof}

Let $a$ be the largest power of $4$ not exceeding $N^r$. Thus
$N^r/4<a\le N^r$ and $a\equiv16\pmod {24}$ for $Y$ sufficiently large.
For a positive odd integer $z$, put
\[
 \psi_a(z)=\sum_{au^2<z}1\pmod2.
\]
Since $u\equiv1$ or $5\pmod6$, we have
\begin{equation}\label{phase}
 \psi_a(z)=\ind_{(1/6,5/6)}
       \left(\left\{\frac{\sqrt z}{6\sqrt a}\right\}\right),
\end{equation}
where $\{x\}$ denotes the fractional part of $x$. Neither endpoint can
occur, since $a$ is even. Let
\begin{align*}
 \mathcal H&=\{h\text{ prime}:\sqrt Y\le h\le1.1\sqrt Y,\
                     h\equiv1\pmod {24}\},\\
 \mathcal P&=\{p\text{ prime}:1.2\sqrt Y\le p\le1.3\sqrt Y,\
                     p\equiv5\pmod {24}\}.
\end{align*}

\begin{lemma}\label{primephase}
Every matrix over $\F_2$ of rank at most $a+1$ differs from
$(\psi_a(hp))_{h\in\mathcal H,\,p\in\mathcal P}$ in at least
$YN^{-\nu}Q^{-O(1)}$ entries.
\end{lemma}

\begin{proof}
Put $\phi(h,p)=\sqrt{hp}/(6\sqrt a)$ and $\e=Q^{-1}L^{-3}$.
We first count the pairs for which $\phi(h,p)$ is at distance greater
than $10\e$ modulo $1$ from all the points
\begin{equation}\label{boundary}
 1/6+j/Q,\quad 5/6+j/Q\qquad(0\le j<Q).
\end{equation}
For fixed $h$ in the indicated interval,
$\partial\phi/\partial p\asymp1/\sqrt a$. For each point in
\eqref{boundary}, the number of exceptional integers $p$ is
$O((\sqrt{Y/a}+1)(\e\sqrt a+1))$, by counting the periods and then
the integers in each interval. The total number of exceptional integer
pairs is $O(YQ(\e+a^{-1/2}))=O(Y/L^3)$. By the prime number theorem
in arithmetic progressions there are $\gg Y/L^2$ prime pairs satisfying
the distance condition.

Set $H_0=Y^{1/4}$ and $\tau^2=6\sqrt a/(QB^{b-1})$. Represent the
coordinates of $x,y\in G$ by $0,1,\ldots,Q-1$. Let
\[
 R_x=\tau\sum_{i=0}^{b-1}x_iB^i,\qquad
 S_y=\tau\sum_{i=0}^{b-1}y_iB^{b-1-i}.
\]
By \eqref{size}, both are $O(a^{1/4}Q^{1/2}B^{(b-1)/2})=o(H_0)$.
Choose $U,V$ independently and uniformly in $[H_0/2,2H_0]$, and put
\[
 h_x=\lfloor(U+R_x)^2\rfloor,\qquad
 p_y=\lfloor(V+S_y)^2\rfloor.
\]
For each fixed $x,y$ and each given pair $h,p$ in the indicated
intervals, the probability of $(h_x,p_y)=(h,p)$ is $\asymp Y^{-1}$.
In fact the two intervals have lengths $\sqrt{h+1}-\sqrt h$ and
$\sqrt{p+1}-\sqrt p$, and lie in the intervals of sampling.

Let $E_0$ be the number of errors of the given matrix. The expected
proportion in $G^2$ of prime pairs satisfying the distance condition
is $\gg L^{-2}$, and the expected proportion of errors is
$O(E_0/Y)$. By Markov's inequality, we may fix $U,V$ so that the first
proportion is $\gg L^{-2}$ and the second is at most $L^4 E_0/Y$.
Indeed, the choices excluded by the latter condition have probability
$O(L^{-4})$. If $E_0=0$, the sample has no errors. Repeated rows or columns do not increase the rank.

Reversing the order of the digits in $S_y$ gives
\[
 \frac{R_xS_y}{6\sqrt a}
 =\frac1Q\sum_{i,j=0}^{b-1}x_i y_jB^{i-j}
 \equiv\frac{x\cdot y}{Q}+O\left(\frac{bQ}{B-1}\right)\pmod1.
\]
The terms with $i>j$ are integers and those with $i<j$ are bounded
by summing a geometric progression. The greatest integer signs
introduce an error $O(a^{-1/2})$ in $\phi$. Hence, by \eqref{digits},
\[
 \phi(h_x,p_y)\equiv\alpha_x+\beta_y+\frac{x\cdot y}{Q}+o(\e)\pmod1,
 \quad \alpha_x=\frac{(U+R_x)V}{6\sqrt a},\quad
 \beta_y=\frac{US_y}{6\sqrt a}.
\]

Keep the rows $h_x\in\mathcal H$ and columns $p_y\in\mathcal P$.
Divide each of the two sets according to the fractional parts of
$\alpha_x$ and $\beta_y$, using $O(\e^{-1})$ intervals of length at
most $\e$. Some rectangle $A_0\times B_0$ contains
$\gg N^2\e^2/L^2$ pairs satisfying the distance condition. In
particular each side has at least $NQ^{-4}$ elements. Fix one of
these pairs. Subtracting $x\cdot y/Q$ permutes the boundary points in
\eqref{boundary}. Throughout the rectangle the sum of the two
individual phases varies by at most $2\e$ modulo $1$. Thus no
endpoint is crossed for any of the $Q$ possible translations, even
after including the errors $o(\e)$. By \eqref{phase}, throughout this
rectangle $\psi_a(h_xp_y)=f(x\cdot y)$ for the characteristic function
of a nonempty proper interval of residues. Lemma~\ref{interval} gives
\[
 L^4 E_0N^2/Y\ge N^{2-\nu}Q^{-O(1)},
\]
which proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem \ref{even}]
For each prime $s\in[Y,2Y]$ with $s\equiv11\pmod {24}$, let
\[
 F_s=\sum_{\substack{1\le j<a\\j\equiv5\pmod {24}}}
              c_{a-j}(s)C^j.
\]
If $h\in\mathcal H$ and $p\in\mathcal P$, then $h\ne p$ and
\[
 K_a(hp,s)=[q^{hp}]F_s=[q^p]T_hF_s.
\]
By Theorem 2.17 of Monsky \cite{M}, $T_hC^j$ is a linear combination
of $C^i$ with $i\le j$ and $i\equiv hj\pmod {24}$ when $(j,6)=1$.
Thus the matrix $(K_a(hp,s))_{h,p}$ has rank at most $\lceil a/24\rceil$.
Adding the constant $\psi_a(s)$ to each entry increases its rank by at
most one. By Lemma~\ref{primephase} and the prime number theorem, we
have
\begin{equation}\label{different}
 K_a(hp,s)\ne\psi_a(hp)+\psi_a(s)
\end{equation}
for at least $Y^2N^{-\nu}Q^{-O(1)}$ triples.

For fixed $h,p$ there are $O(\sqrt{Y/a})$ values of $s$ such that
$hp+s=au^2$. For each $u\ll\sqrt{Y/a}$ there are $O(\sqrt Y)$ values
of $s$ for which $h$ or $p$ divides $s-au^2$. We discard at most
$O(Y^2/\sqrt a)$ triples in this way. Since $\nu<r/2$, this is
$o(Y^2N^{-\nu}Q^{-C_0})$ for every fixed $C_0$. Also $s$ cannot divide
a positive $hp-au^2$, since the quotient would be less than $2$ and
congruent to $23$ modulo $24$.

By Lemma~\ref{composite}, each summand on the left hand side of
\eqref{identity} with $d=hp$ is now a single partition number modulo
$2$. If all of them were odd, the sum would be $\psi_a(hp)+\psi_a(s)$,
contrary to \eqref{different}. Hence some $p(n)$ is even, where
\[
 24n-1=hp(s-au^2)\quad\text{or}\quad 24n-1=s(hp-au^2).
\]
Both expressions are congruent to $23$ modulo $24$ and less than $4Y^2$.
For a fixed $n$, $24n-1$ has $O(1)$ prime factors exceeding or equal
to $\sqrt Y$. In the first case, $h,p,u$ determine $s$. In the second
case, $s,u$ determine $hp$, and $h,p$ lie in disjoint intervals.
Thus each $n$ is counted $O(\sqrt{Y/a})$ times.

Taking $Y=\sqrt X$, we obtain from \eqref{size}
\begin{align*}
 \ev(X)&\ge Y^{3/2}N^{r/2-\nu}Q^{-O(1)}\\
 &\ge X^{\,3/4+(r/2-1+\sqrt{1-r^2})/(2(4+r))}
          \exp\big(-O(\sqrt{\log X\log\log X})\big).
\end{align*}
The exponent of $X$ is maximal when $3\sqrt{1-r^2}=4r+1$.
Substituting $r=(6\sqrt6-4)/25$ gives the desired result.
\end{proof}

\section{A sum of partition functions}

For the rest of the paper, let $a=4^k$ with $k\ge2$, unless
otherwise stated. Put
\[
 \Delta_{\B}(w)=\sum_{b\in\B}A(b^2w).
\]
If $w=24n-1$, then $\Delta_{\B}(w)=\sum_{b\in\B}p(n_b)$ in $\F_2$.

We first explain the case $\B=\{1,5\}$. Let $P,R$ be distinct primes
congruent to $5$ modulo $6$, both quadratic nonresidues modulo $5$.
Consider
\begin{equation}\label{six}
 J_a(P,R)=\sum_{\substack{0\le i,j\le2\\i\ne j}}K_a(25^iP,25^jR).
\end{equation}
Let $d=25^iP,\ s=25^jR$ in \eqref{identity}. Suppose that in each
of these six equations $\gamma_a(d,s)=0$ and
\begin{equation}\label{exc}
 P\nmid s-au^2\quad(au^2<s),\qquad R\nmid d-au^2\quad(au^2<d).
\end{equation}
We shall show that
\begin{equation}\label{5case}
\begin{split}
 J_a(P,R)={}&\sum_{\substack{av^2<625R\\v\ge1,\ (v,30)=1}}
                  \Delta_{\B}(P(625R-av^2))\\
 &+\sum_{\substack{av^2<625P\\v\ge1,\ (v,30)=1}}
                  \Delta_{\B}(R(625P-av^2)).
\end{split}
\end{equation}

In the first sum of \eqref{identity}, put $l=\min(j,v_5(u))$,
$u=5^lv$ and $m=j-l$. Then
\[
 25^jR-au^2=25^l c,\qquad c=25^mR-av^2.
\]
If $m>0$, then $5\nmid v$. If $m=0$, then $R$ is a quadratic
nonresidue modulo $5$. Thus $5\nmid c$ in either case. Write
$A_t=A(25^tPc)$. By Lemma~\ref{composite} the summand is
$\sum_{t=|i-l|}^{i+l}A_t$. For fixed $m,v$, the terms for $m=0$
cancel in pairs on interchanging $i$ and $j$. For $m=1$, the two
possibilities $(j,l)=(1,0),(2,1)$ give
\[
 (A_0+A_2)+(A_1+A_0+A_1+A_2)=0.
\]
For $m=2$ we have $(j,l)=(2,0)$, which gives $A_0+A_1$.
Interchanging $P$ and $R$ gives \eqref{5case}.

\begin{example}
Let $P=17,\ R=23$ and $a=256$. In lexicographical order of $(i,j)$,
the six terms of \eqref{six} are $1,1,1,0,0,0$. The three terms on
the right hand side of \eqref{5case} are given below. The last two
columns are taken modulo $2$.
\[
\begin{array}{r|r|r|c|c}
 w&n&25n-1&p(n)&p(25n-1)\\ \hline
 240023&10001&250024&1&1\\
 31127&1297&32424&0&1\\
 238487&9937&248424&0&0
\end{array}
\]
In particular, $p(1297)$ is even and $p(32424)$ is odd.
\end{example}

We now prove a generalization of \eqref{5case}. For each $r\in S$
put $e_{r,j}=T_{r^{2j}}$ for $j\ge0$. By \eqref{hecke} we have
\begin{equation}\label{local}
 e_{r,i}e_{r,j}=\sum_{t=|i-j|}^{i+j}e_{r,t}.
\end{equation}
Indeed, the recurrence following \eqref{hecke} gives
$T_{r^u}T_{r^v}=\sum_{l=0}^{\min(u,v)}T_{r^{u+v-2l}}$ by induction.
We may first work in the formal algebra with basis $e_{r,j}$ and
multiplication \eqref{local}, and then let these elements act on
series. This avoids any assumption of linear independence on a
finite dimensional space.

For a vector $\mathbf i=(i_r)_{r\in S}$ of nonnegative integers write
\[
 b_{\mathbf i}=\prod_{r\in S}r^{i_r},\qquad
 E_{\mathbf i}=\prod_{r\in S}e_{r,i_r},\qquad
 D_{\B}=\sum_{b\in\B}T_{b^2}.
\]
Define the coefficients $\lambda_{\mathbf i,\mathbf j}$ over $\F_2$ by
\begin{equation}\label{lambda}
\begin{split}
 \Lambda_{\B}
 &=(D_{\B}\otimes D_{\B})
       \prod_{r\in S}(e_{r,1}\otimes I+I\otimes e_{r,1})\\
 &=\sum_{\mathbf i,\mathbf j}
    \lambda_{\mathbf i,\mathbf j}E_{\mathbf i}\otimes E_{\mathbf j}.
\end{split}
\end{equation}
Let
\begin{equation}\label{generalJ}
 J_a(P,R)=\sum_{\mathbf i,\mathbf j}
 \lambda_{\mathbf i,\mathbf j}
 K_a(b_{\mathbf i}^2P,b_{\mathbf j}^2R).
\end{equation}
When $\B=\{1,5\}$, \eqref{local} gives precisely \eqref{six}.
When $\B=\{1\}$, we use the empty product $1$ and the unique empty
vector, so $J_a(P,R)=K_a(P,R)$.

\begin{lemma}\label{eliminate}
Let $P,R$ be distinct primes congruent to $5$ modulo $6$, both
quadratic nonresidues modulo every $r\in S$. Assume that
$\gamma_a(d,s)=0$ and \eqref{exc} hold whenever
$(d,s)=(b_{\mathbf i}^2P,b_{\mathbf j}^2R)$ and
$\lambda_{\mathbf i,\mathbf j}\ne0$. There is a finite set
$\mathcal L$ of positive integers depending only on $\B$ such that
\begin{equation}\label{sumdelta}
\begin{split}
 J_a(P,R)={}&\sum_{c\in\mathcal L}
 \sum_{\substack{av^2<c^2R\\v\in\U,\ (v,c)=1}}
        \Delta_{\B}(P(c^2R-av^2))\\
 &+\sum_{c\in\mathcal L}
 \sum_{\substack{av^2<c^2P\\v\in\U,\ (v,c)=1}}
        \Delta_{\B}(R(c^2P-av^2)).
\end{split}
\end{equation}
Every $c\in\mathcal L$ has precisely the prime divisors in $S$.
If $J_a(P,R)=1$, then all the arguments $w$ of $\Delta_{\B}$ in
\eqref{sumdelta} satisfy
\[
 w\equiv23\pmod {24},\qquad \leg{w}{r}=-\leg{-1}{r}\quad(r\in S).
\]
\end{lemma}

\begin{proof}
We consider the first sum of \eqref{identity}. Put
$l_r=\min(j_r,v_r(u))$, $\mathbf m=\mathbf j-\mathbf l$ and
$u=b_{\mathbf l}v$. Then
\[
 b_{\mathbf j}^2R-au^2=b_{\mathbf l}^2 z,\qquad
 z=b_{\mathbf m}^2R-av^2>0,\qquad (v,b_{\mathbf m})=1.
\]
For $m_r>0$, $r\nmid z$ since $r\nmid v$. For $m_r=0$, the
nonresidue condition on $R$ gives $r\nmid z$ as well. Conversely,
for fixed $\mathbf m,v$ satisfying these conditions, each
$\mathbf j\ge\mathbf m$ gives exactly one $u$.

Let $L_{\mathbf m}E_{\mathbf j}=E_{\mathbf j-\mathbf m}$ if
$\mathbf j\ge\mathbf m$ coordinatewise and $0$ otherwise.
By \eqref{Bdt}, \eqref{exc} and \eqref{local}, the contribution for
fixed $\mathbf m,v$ is obtained from
\[
 \sum_{\mathbf i,\mathbf j}\lambda_{\mathbf i,\mathbf j}
              E_{\mathbf i}L_{\mathbf m}(E_{\mathbf j})
\]
by replacing each $E_{\mathbf t}$ linearly by $A(b_{\mathbf t}^2Pz)$.
Here the possible divisors at $r$ have exponents from $0$ to
$2\min(i_r,l_r)$.

At a single prime suppress the subscript $r$ and write $e_j=0$ for
$j<0$. Using \eqref{local}, we have for $m,t\ge0$
\begin{equation}\label{shift}
 L_m(e_1e_t)+e_1 L_m(e_t)
 =\big(\ind_{m=t+1}+\ind_{m=t>0}\big)e_0.
\end{equation}
Indeed, $e_1e_0=e_1$ and $e_1e_t=e_{t-1}+e_t+e_{t+1}$ for $t>0$.
Expanding \eqref{lambda} in the second factor $D_{\B}$ and using
\eqref{shift} at each prime gives
\[
 \sum_{\mathbf i,\mathbf j}\lambda_{\mathbf i,\mathbf j}
      E_{\mathbf i}L_{\mathbf m}(E_{\mathbf j})
   =\kappa_{\mathbf m}D_{\B},
\quad
 \kappa_{\mathbf m}=\sum_{b\in\B}\prod_{r\in S}
 \big(\ind_{m_r=v_r(b)+1}+\ind_{m_r=v_r(b)>0}\big).
\]
Only finitely many $\mathbf m$ occur and $\kappa_{\mathbf m}=1$
implies $m_r>0$ for all $r\in S$. Taking
$\mathcal L=\{b_{\mathbf m}:\kappa_{\mathbf m}=1\}$ and using the
symmetry in $P,R$ gives \eqref{sumdelta}. To see that $\mathcal L$
is nonempty, take the lexicographically largest vector $(v_r(b))_{r\in S}$
among $b\in\B$ for a fixed ordering of $S$. Only this $b$ contributes
when $m_r=v_r(b)+1$ for every $r\in S$.

If $J_a(P,R)=1$, some term in \eqref{generalJ} is nonzero.
Hence $P+R\equiv a\pmod {24}$. It follows that
$P(c^2R-av^2)\equiv-P^2\equiv23\pmod {24}$. Modulo $r\in S$ the same
integer is congruent to $-Pav^2$, which gives the asserted Legendre
symbol. The other sum is treated in the same way.
\end{proof}

\begin{example}
For $\B=\{1,35\}$ and $S=\{5,7\}$ the term $b=1$ contributes the
vector $(1,1)$, and the term $b=35$ contributes
$(1,1),(1,2),(2,1),(2,2)$. The two occurrences of $(1,1)$ cancel.
Thus $\mathcal L=\{175,245,1225\}$. Here \eqref{mainodd} says that
$p(n)$ and $p(1225n-51)$ have different parities for
$\gg V(X)$ integers $n$ with $1225n-51\le X$,
$\leg{24n-1}{5}=-1$ and $\leg{24n-1}{7}=1$.
\end{example}

\section{The action of Hecke operators}

Let $W_i$ be the vector space over $\F_2$ spanned by $C^j$ with
$j>0$ and $j\equiv i\pmod6$, where $i=1,5$. Put $W=W_1+W_5$,
$x=T_7$, $y=T_{13}$ and $\ff=(x,y)\subset\F_2[[x,y]]$. We shall
use the following results of Monsky \cite{M}. His $D$ is our $C$.

For $n=\sum_i n_i2^i$ with $n_i=0$ or $1$, let $g(n)=\sum_i n_i4^i$.
Put
\[
 f_{u,v}=C^{5+6g(u)+12g(v)},\qquad
 S_l=\langle f_{u,v}:u+v<l\rangle,\qquad G_l=S_{l+1}/S_l.
\]
Here $u,v$ are arbitrary nonnegative integers. By separating the even
and odd positions in the binary expansion, we see that the $f_{u,v}$
form a basis of $W_5$. By \cite[Definition 4.7, Corollary 4.13 and
Theorem 4.14]{M}, $S_l$ has another basis $m_{u,v}$, $u+v<l$, such
that
\[
 m_{0,0}=C^5,\qquad xm_{u,v}=m_{u-1,v},\qquad
 ym_{u,v}=m_{u,v-1},
\]
where a negative subscript gives zero. Thus $G_l$ is in perfect
duality with the homogeneous polynomials of degree $l$ in $x,y$,
by applying a polynomial and taking the coefficient of $C^5$.
If $F\ne0$ is homogeneous of degree $d\le l$, the mapping
\begin{equation}\label{kernel}
 F:G_l\longrightarrow G_{l-d}
\end{equation}
has kernel of dimension $d$. In fact the dual mapping is
multiplication by $F$, which is injective.

By Corollary 4.21 and Theorem 5.5 of \cite{M}, for each prime $r>3$,
$U(r)=T_r^2$ acts on $W$ as a power series in $\ff^2$. Indeed, $T_r$
is either a series in $\ff$ or $T_5$ times a series in $\F_2[[x,y]]$,
and $T_5^2$ is the square of a series in $\ff$. By \eqref{hecke},
$T_{r^{2j}}$ is a polynomial in $U(r)$. The series for $U(r)$ and
$D_{\B}$ are nonzero. To see this, put $b_0=\max\B$ and observe that
\[
 [q^5]U(r)C^{5r^2}=1,\qquad
 [q^5]D_{\B}C^{5b_0^2}=1.
\]
In each case only the largest subscript in the coefficient formula
can contribute. Write $d_r=\ord_{\ff}U(r)\ge2$ and
$e=\ord_{\ff}D_{\B}\ge0$, where the order is the least total degree
of a nonzero term.

In $W_5\otimes W_5$ define
\[
 \T=\sum_{\substack{1\le j<a\\j\equiv5\pmod6}}
         C^j\otimes C^{a-j},\qquad
 \J=\Lambda_{\B}\T.
\]
Since $a\equiv4\pmod6$, the right hand factor also belongs to $W_5$.
As $e_{r,1}=I+U(r)$, we have
\begin{equation}\label{tensor}
 \J=(D_{\B}\otimes D_{\B})\prod_{r\in S}
       \big(U(r)\otimes I+I\otimes U(r)\big)\T .
\end{equation}
For primes $P,R\notin S$ with $P,R\equiv5\pmod6$,
\begin{equation}\label{tensorco}
 ([q^P]\otimes[q^R])\J=J_a(P,R).
\end{equation}
Indeed, $[q^P]E_{\mathbf i}C^j=c_j(b_{\mathbf i}^2P)$ since
$P\notin S$, and a nonzero coefficient requires $j\equiv5\pmod6$.

Give $f_{u,v}$ degree $u+v$. For a tensor of total degree at most $H$,
its terms of degree $H$ give well-defined elements of
$G_l\otimes G_{H-l}$, $0\le l\le H$. We call their matrix ranks
the ranks in bidegree $(l,H-l)$. These ranks do not depend on the
bases chosen in the quotients.

\begin{lemma}\label{digitslemma}
The greatest total degree of $\T$ is $H=2^k-3$. If $R_l$ is the rank
in bidegree $(l,H-l)$, then in $\Z[z]$ we have
\begin{equation}\label{gen}
 \sum_l R_l z^l=z^{2^{k-2}-1}(1+z)
 \prod_{i=0}^{k-3}(1+z^{2^i}+z^{2^{i+1}}).
\end{equation}
\end{lemma}

\begin{proof}
For a term $f_{u,v}\otimes f_{u',v'}$ of $\T$ we have
\[
 g(u)+g(u')+2g(v)+2g(v')=(4^k-10)/6.
\]
The number on the right has $k-1$ digits to base $4$, with $a_0=1$
and $a_i=2$ for $1\le i\le k-2$. Write $s_i=u_i+u'_i$ and
$t_i=v_i+v'_i$ for the sums of the corresponding binary digits.
If $c_i$ is the carry into position $i$, then $c_i=0$ or $1$,
$c_0=c_{k-1}=0$, and
\[
 s_i+2t_i+c_i=a_i+4c_{i+1},\qquad
 s_i+t_i\le a_i+2c_{i+1}-c_i.
\]
In fact, if $c_{i+1}=1$, then $t_i=2$ since $s_i\le2$ and
$c_0=0$. Equality in the last inequality holds exactly when
$t_i=2c_{i+1}$. Multiplying by $2^i$ and summing gives
\[
 u+v+u'+v'\le\sum_i2^ia_i=2^k-3.
\]
For any choice of the intermediate carries, equality is attained by
taking $s_i=a_i-c_i$ and $t_i=2c_{i+1}$.

Each exponent $j$ determines $a-j$ and conversely. Hence each row
and column in a fixed bidegree contains at most one nonzero entry.
Its rank equals the number of terms. We now count the choices of
$l=u+v$ giving equality. We have $u_0=0$ or $1$ and $v_{k-2}=0$. For $1\le i\le k-2$,
if $c_i=0$, then $u_i=1$ and $v_{i-1}=0$. If $c_i=1$, then
$u_i=0$ or $1$ and $v_{i-1}=1$. Thus the three possible contributions
of these two positions to $l$ are $2^{i-1},2^i,3\cdot2^{i-1}$.
Multiplying the corresponding polynomials gives \eqref{gen}.
\end{proof}

For example, when $k=11$, the coefficients of $z^{847}$ and $z^{849}$
in \eqref{gen} are $45$ and $79$, respectively. The difference between
nearby ranks is useful since the two summands in a factor of
\eqref{tensor} lower the degree on different sides.

\begin{lemma}\label{largerank}
Let $H'=H-\sum_{r\in S}d_r-2e$. For all sufficiently large $k$,
$\J$ has total degree at most $H'$ and some bidegree $(l,H'-l)$
has rank greater than $16$.
\end{lemma}

\begin{proof}
By \eqref{kernel}, only the terms of least degree in the series
in \eqref{tensor} can contribute in total degree $H'$. We apply the
factors indexed by $r\in S$ in any fixed order, before applying
$D_{\B}\otimes D_{\B}$. Let $Q_l$ denote the ranks at the current
total degree, starting with $Q_l=R_l$. After applying a factor of
order $d=d_r$, lower the total degree by $d$ and denote the new
ranks by $Q'_l$. Then
\begin{equation}\label{ranks}
 |Q_l-Q_{l+d}|-d\le Q'_l\le Q_l+Q_{l+d}.
\end{equation}
Indeed, the two summands come from the blocks with left degrees
$l$ and $l+d$. By \eqref{kernel} each loses at most $d$ in rank.
The rank of their sum is at least the difference of their ranks
in absolute value. We put ranks outside the range equal to zero.
The inequalities still hold at the ends, since a factor of degree
less than $d$ has dimension at most $d$.

Put $M_k=\max_l R_l$, $L_0=2^{k-2}-1$ and $D_0=\sum_{r\in S}d_r$.
For $0\le h\le k-2$ put
\[
 A_h(z)=(1+z)\prod_{i=0}^{h-1}(1+z^{2^i}+z^{2^{i+1}}),\qquad
 a_h(t)=[z^t]A_h(z).
\]
The degree of $A_h$ is $2^{h+1}-1$ and $A_h(1)=2\cdot3^h$.
Thus $\max_t a_h(t)\ge(3/2)^h$. In particular $M_k\to\infty$.
For fixed $t\ge0$, $a_h(t)$ is bounded and
\[
 a_h(2^h+t)=a_{h-1}(2^{h-1}+t)+a_{h-1}(t)=O_t(h+1).
\]
By \eqref{gen} we may write
$\sum_l R_lz^{l-L_0}=A_h(z)B_h(z^{2^h})$ with nonnegative integral
coefficients. Hence each coefficient of $B_h$ is at most
$(2/3)^h M_k$. It follows that for $2^h>2D_0$,
\begin{equation}\label{small}
 R_l\ll_{\B}(h+1)(2/3)^h M_k
 \quad\text{if}\quad l-L_0\equiv t\pmod {2^h},\quad 0\le t\le2D_0.
\end{equation}
Only $a_h(t)$ and $a_h(2^h+t)$ can occur in this coefficient.

By the upper bound in \eqref{ranks}, at any intermediate step
\[
 Q_l\le2^{|S|}\max_{0\le i\le D_0}R_{l+i}.
\]
Starting at any $l$, add $d$ repeatedly until
$l+jd-L_0$ lies between a multiple of $2^h$ and that multiple plus
$d-1$. This requires at most $2^h+1$ steps. By \eqref{small}
and the lower bound in \eqref{ranks},
\[
 \max_l Q_l\ll_{\B}(h+1)(2/3)^hM_k
                 +(2^h+1)(\max_l Q'_l+d).
\]
If $\max_l Q'_l=o(M_k)$ along a subsequence, first let $k$ tend to
infinity along it and then let $h$ tend to infinity. We obtain
$\max_l Q_l=o(M_k)$ along the same subsequence. Repeating this argument
backwards would give $M_k=o(M_k)$. Thus after all these factors the
maximum rank is $\gg_{\B} M_k$. This is immediate also when $S$ is
empty. Finally $D_{\B}\otimes D_{\B}$ decreases the maximum rank by
at most $2e$, again by \eqref{kernel}. This proves the lemma.
\end{proof}

\section{A result on pairs of primes}

Let $\Gamma$ be the Galois group of the maximal pro-$2$ extension of
$\Q$ unramified outside $2$ and $3$. Let $\chi$ be the cyclotomic
character modulo $24$. Since $\Q(\zeta_{24})$ is contained in this
extension, $\chi$ maps $\Gamma$ onto $(\Z/24\Z)^\times$.

We recall the level $9$ Galois pseudorepresentation of Charlton,
Mauth and Medvedovsky \cite[Definition 3.7 and Section 6.1]{CMM}.
Its trace $t$ is a continuous class function with values in the
modulo $2$ Hecke algebra. We have
\begin{equation}\label{trace}
 \begin{split}
 &t(1)=0,\quad t(g^{-1})=t(g),\quad t(\Frob_p)=T_p\quad(p>3),\\
 &t(g)t(h)=t(gh)+t(g^{-1}h).
 \end{split}
\end{equation}
By \cite[Section 6.1 (iv)--(ix)]{CMM}, $C^j$ belongs to $K(9)$ for
$(j,6)=1$. The action of $t(g)$ takes exponents in a residue class
$i$ modulo $24$ to exponents in $\chi(g)i$. This follows also from
the density of Frobenius classes. If $\chi(g)\equiv1\pmod6$, then
$t(g)$ acts on $W_5$ as a series in $\ff$. Indeed, this is true for
the Frobenius elements by \cite[Theorems 4.16 and 4.17]{M}, and
$\ff$ is compact in the topology of coefficientwise convergence.
Its action on each $S_l$ depends on only finitely many coefficients.

For $u\in\Gamma$ put $\ell_u(f)=[q]t(u)f$ and let
\[
 j_a(u,v)=(\ell_u\otimes\ell_v)\J.
\]
By \eqref{tensorco} and \eqref{trace},
$j_a(\Frob_P,\Frob_R)=J_a(P,R)$ for the primes under consideration.

\begin{lemma}\label{measure}
For all sufficiently large $k$, the normalized Haar measure of
\[
 \{(u,v)\in\Gamma^2:\chi(u),\chi(v)\equiv5\pmod6,\ j_a(u,v)=1\}
\]
is at least $8^{-2}2^{-8}$.
\end{lemma}

\begin{proof}
Take $g,h$ to be Frobenius elements at $7,13$, respectively.
We have $t(g)=x$ and $t(h)=y$. Let $z=t(gh)$. Since
$\chi(gh)=19\pmod {24}$, $z$ belongs to $\ff$ on $W_5$.
It takes $S_2=\langle C^5,C^{11},C^{17}\rangle$ into $S_1$.
But none of $19\cdot5,19\cdot11,19\cdot17$ is congruent to $5$
modulo $24$. Thus $z$ annihilates $S_2$ and $z\in\ff^2$.

Write $[g,h]=ghg^{-1}h^{-1}$ and put
\[
 w_1=[g,h],\qquad w_{i+1}=[g,w_i],\qquad D_i=t(w_i).
\]
It follows from \eqref{trace} that
\begin{equation}\label{rec}
 D_1=x^2+y^2+z^2+xyz,\qquad D_{i+1}=D_i(D_i+x^2).
\end{equation}
In fact, applying \eqref{trace} to $gh,hg$ gives
$z^2=D_1+t(g^2h^2)$, and applying it twice more gives
$t(g^2h^2)=xyz+x^2+y^2$. Since $g^{-1}w_i$ is conjugate to $g^{-1}$,
we have $t(gw_i)=x(1+D_i)$. Replacing $h$ by $w_i$ in the formula
for $D_1$ gives the second assertion of \eqref{rec}.

The first homogeneous part of $D_1$ is $x^2+y^2$. For $i\ge2$,
the first homogeneous part of $D_i$ is
$x^{2i-4}y^2(x^2+y^2)$. Let $D'_j$ be obtained by interchanging
$g$ and $h$. Given nonnegative integers $b,c$, take
$i=2+\lfloor b/2\rfloor$ and $j=2+\lfloor c/2\rfloor$. The product
\[
 D_iD'_j x^{b-2\lfloor b/2\rfloor}y^{c-2\lfloor c/2\rfloor}
\]
contains at most four traces and its first homogeneous part is
\[
 x^by^c x^2y^2(x^2+y^2)^2.
\]
In each degree $n\ge8$ these polynomials span a space of codimension
$8$, since multiplication by $x^2y^2(x^2+y^2)^2$ is injective.

Choose the bidegree in Lemma~\ref{largerank}. Its rank exceeds $16$,
so both degrees are at least $16$. Restricting the two dual spaces to
the subspaces just obtained decreases the rank by at most $8+8$.
Thus we can choose one displayed product $V_1$ and one $V_2$ in the
two degrees such that
\begin{equation}\label{detect}
 (V_1\otimes V_2)\J=C^5\otimes C^5.
\end{equation}
Indeed the least degrees add up to $H'$, so all lower terms of $\J$
are killed. At total degree $H'$ every other bidegree is killed on
at least one side. The higher terms of the products give zero as well.

By \cite[Proposition 6.1]{CMM} and continuity, $\ell_u(C^5)=1$
whenever $\chi(u)=5\pmod {24}$. For $\chi(u)=\chi(v)=5\pmod {24}$,
apply $\ell_u\otimes\ell_v$ to \eqref{detect}. By \eqref{trace},
the result is a sum of at most $2^8$ values $j_a(\sigma u,\tau v)$
equal to $1$ in $\F_2$. Here the translating elements are fixed
and all have cyclotomic character $1$ modulo $6$, since they are
products of commutators, $g,h$ and their inverses. The set of starting
pairs has measure $8^{-2}$. Translation invariance of Haar measure
now gives the lemma.
\end{proof}

\begin{lemma}\label{primes}
Let $a=4^k$ be the largest power of $4$ not exceeding
$10^{-3}\log\log Y$. There are $\gg_{\B}Y^2/(\log Y)^2$ ordered pairs
of primes $P,R$ in $[Y,2Y]$ satisfying
\[
 P,R\equiv5\pmod6,\qquad
 \leg{P}{r}=\leg{R}{r}=-1\ (r\in S),\qquad J_a(P,R)=1.
\]
\end{lemma}

\begin{proof}
Let $W_{\le a}$ be the space spanned by $C^j$ with $1\le j\le a$ and
$(j,6)=1$. Its dimension is $(a-1)/3$. By Theorem 2.17 of \cite{M}
it is stable under all $T_p$ with $p>3$. Let $\mathcal A$ be the
algebra generated by these operators and $I$ on $W_{\le a}$. The map
\[
 \mathcal A\longrightarrow W_{\le a}^*,\qquad
 T\longmapsto(f\mapsto[q]Tf)
\]
is injective. In fact $[q^n]Tf=[q]TT_nf$ for $(n,6)=1$, and the
remaining coefficients are zero. Therefore
$|\mathcal A|\le2^{(a-1)/3}$. Since both factors of $\T$ belong to
$W_{\le a}$, it suffices to know the image of $t$ in $\mathcal A$
to determine $j_a$. By \cite[Section 6.1 (v), (vi)]{CMM}, restriction
of the completed Hecke algebra to this finite Hecke-stable space is
continuous and its image lies in $\mathcal A$.

The resulting trace is continuous and factors through a finite
$2$-group $\Gamma_0$ by compactness. This group has at most three
generators. Indeed the square classes giving quadratic extensions
unramified outside $2,3$ are generated by $-1,2,3$. Thus
the space of homomorphisms from $\Gamma_0$ to $\F_2$ has dimension at
most three. The assertion follows from the Burnside basis theorem.

We give a bound for the order of a quotient determining this trace.
Extend $t$ linearly to $\mathcal A[\Gamma_0]$ and take the quotient by
\[
 \{u:t(uv)=0\text{ for all }v\in\mathcal A[\Gamma_0]\}.
\]
This is a two-sided ideal since $t(uv)=t(vu)$. For group elements
$u,v$ we have in the quotient
\begin{align*}
 u+u^{-1}&=t(u)1,\\
 vu&=uv+t(u)v+t(v)u+(t(uv)+t(u)t(v))1.
\end{align*}
The first identity follows from \eqref{trace} on multiplying by an
arbitrary group element and taking traces. The second follows by
expanding $uv+v^{-1}u^{-1}=t(uv)1$. Since $u^2=t(u)u+1$, induction
on the length of a word and the number of inversions expresses it as
a linear combination of the eight ordered square-free monomials in
three generators. The image of $\Gamma_0$ in the units of this
algebra therefore has order at most $|\mathcal A|^8$. This image
determines the trace, by taking $v=1$ in the definition of the ideal.

Adjoin $\Q(\zeta_{24})$ to the field corresponding to this image.
The resulting extension is unramified outside $2,3$. It is linearly
disjoint from the compositum of the quadratic fields
$\Q(\sqrt{(-1)^{(r-1)/2}r})$ for $r\in S$. Indeed every nontrivial
quadratic subfield of the latter is ramified at some $r\in S$, and
every nontrivial subextension contains a quadratic field. By quadratic
reciprocity the extra conditions in the lemma have proportion
$2^{-2|S|}$ for a pair. Write $E$ for the full compositum and $n_E$
for its degree. We have
\begin{equation}\label{degree}
 n_E\le8\cdot2^{|S|}\cdot2^{8(a-1)/3}\le(\log Y)^{1/100}
\end{equation}
for sufficiently large $Y$.

Let $\Delta_E$ be the absolute discriminant of $E$. By Proposition 6
of Serre \cite{S}, since $E/\Q$ is Galois,
\[
 \Delta_E\le \left(6\prod_{r\in S}r\right)^{n_E-1}n_E^{n_E}.
\]
Thus $\log\Delta_E\ll_{\B}n_E\log(2n_E)$ and
$10n_E(\log\Delta_E)^2=o(\log Y)$. We can apply the effective
Chebotarev density theorem of Lagarias and Odlyzko
\cite[Theorems 1.3 and 1.4]{LO}. If there is an exceptional zero
$\beta_0$, the bound of Stark quoted there gives
\[
 1-\beta_0\gg\min\{1/\log\Delta_E,\Delta_E^{-1/n_E}\}
       \gg_{\B}\frac1{n_E\log(2n_E)}.
\]
In particular $(1-\beta_0)\log Y\gg_{\B}(\log Y)^{99/100}/\log\log Y$.
For $x=Y,2Y$ and every conjugacy class $\mathcal C$ the error in
the prime counting formula is bounded by
\[
 \frac{|\mathcal C|}{n_E}\Li(x^{\beta_0})+
 O\left(x\exp\left(-c\sqrt{\log x/n_E}\right)\right)
       =o\left(\frac{Y}{n_E\log Y}\right)
\]
by \eqref{degree}. The first term is omitted if there is no exceptional
zero. Thus the number of primes in $[Y,2Y]$ belonging to $\mathcal C$
is $(1+o(1))|\mathcal C|Y/(n_E\log Y)$ uniformly in $\mathcal C$.
Since $j_a$ is a class function in each variable, multiplying these
estimates and summing over the appropriate pairs of classes proves
the result by Lemma~\ref{measure}.
\end{proof}

\section{Proof of Theorem \ref{odd}}

We shall use the following form of the sieve estimate of Bella\"iche,
Green and Soundararajan \cite[Section 3]{BGS}. We give the details
concerning the dependence on $a$.

\begin{lemma}\label{sieve}
Let $c$ be a fixed positive integer, $Z=2c^2Y$ and
$\mathcal A\subset[1,Z]\cap\Z$. Let $a$ be a power of $4$ with
$1\le a\le(\log Y)^4$. The number of primes $p\in[Y,2Y]$ of the form
$c^2p=z+av^2$ with $z\in\mathcal A$ and $v$ a positive integer is
\[
 \ll_c \frac{\sqrt{Y/a}}{\log Y}
          \big(|\mathcal A|\log\log Y+\sqrt Y\big).
\]
\end{lemma}

\begin{proof}
For fixed $z$, put $V_0=\sqrt{Z/a}$. For primes $\ell\le V_0^{1/2}$
with $\ell\nmid2c$, we must have $z+av^2\not\equiv0\pmod\ell$.
Since $a$ is a square and a unit modulo $\ell$, there are exactly
$1+\chi_{-4z}(\ell)$ forbidden residue classes, where $\chi_{-4z}$
is the Kronecker character. Applying the upper bound sieve as in
the proof of Lemma 6 of \cite{BGS} to $1\le v\le V_0$, we obtain
\begin{align*}
 &\ll V_0\prod_{\substack{\ell\le V_0^{1/2}\\\ell\nmid2c}}
       \left(1-\frac{1+\chi_{-4z}(\ell)}{\ell}\right)\\
 &\ll_c\frac{\sqrt{Y/a}}{\log Y}\,S_Z(z),\qquad
 S_Z(z)=\prod_{\ell\le Z^{1/4}}
              \left(1-\frac{\chi_{-4z}(\ell)}{\ell}\right).
\end{align*}
Here and below the products are over primes. The change of the upper
limit follows from Mertens' theorem, since $\log V_0\asymp\log Z$.

Write $-4z=\Delta t^2$ with $\Delta$ a fundamental discriminant.
As in \cite{BGS}, call $\Delta$ good if $L(s,\chi_\Delta)$ has no
zero in $\Re s>99/100$, $|\Im s|\le|\Delta|$, and bad otherwise.
By Lemma 7 and the estimates preceding and following (7) of \cite{BGS},
\[
 S_Z(z)\ll
 \begin{cases}
 \log\log Z,&\Delta\text{ good},\\
 |\Delta|^{1/12}t/\varphi(t),&\Delta\text{ bad},
 \end{cases}
\]
and there are $O(H^{1/10})$ bad $\Delta$ with $H\le|\Delta|\le2H$.
Since $\sum_{t\le T}t/\varphi(t)\ll T$, we have
\[
 \sum_{\substack{z\le Z\\\Delta\ {\rm bad}}} S_Z(z)
 \ll\sum_{\Delta\ {\rm bad}}|\Delta|^{1/12}
            \sum_{t\le2\sqrt{Z/|\Delta|}}\frac{t}{\varphi(t)}
 \ll\sqrt Z\sum_{\Delta\ {\rm bad}}|\Delta|^{-5/12}\ll\sqrt Z.
\]
The estimate for $t/\varphi(t)$ follows by summing
$\sum_{d\mid t}\mu^2(d)/\varphi(d)$, and the last series converges
by the preceding bound on dyadic intervals. Combining the two cases
proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem \ref{odd}]
Choose $a$ as in Lemma~\ref{primes}. The primes there are distinct
since $P+R\equiv a\pmod {24}$ is impossible for $P=R$ odd.
For each of the finitely many pairs of vectors in \eqref{generalJ},
we omit the pairs for which
\[
 b_{\mathbf i}^2P+b_{\mathbf j}^2R=au^2
\]
or \eqref{exc} fails. In the first case $P,u$ determine $R$. If
$P$ divides $b_{\mathbf j}^2R-au^2>0$, the quotient is bounded in
terms of $\B$, so $P,u$ give $O_{\B}(1)$ choices of $R$. The other
case is similar. Since $u\ll_{\B}\sqrt{Y/a}$, altogether we omit
$O_{\B}(Y\sqrt{Y/a})$ pairs.

By Lemma~\ref{eliminate} we can select from each remaining pair
a term with $\Delta_{\B}(w)=1$, where
\begin{equation}\label{w}
 w=pz,\quad c^2p'=z+av^2,\quad
 \{p,p'\}=\{P,R\},\quad c\in\mathcal L .
\end{equation}
We have $w\ll_{\B}Y^2$ and $w$ satisfies the residue conditions in
that lemma. Let $M_0$ be the number of distinct $w$ selected. For
fixed $p,c$ let $\mathcal A_{p,c}$ be the set of $z$ used in
\eqref{w}. Each $w$ has at most two distinct prime divisors at least
$Y$ for sufficiently large $Y$. Since $\mathcal L$ is fixed,
\[
 \sum_{p,c}|\mathcal A_{p,c}|\ll_{\B}M_0.
\]
For given $p,p'$ there are at most two orders for $P,R$. Applying
Lemma~\ref{sieve} for each $p,c$ and summing, we obtain
\[
 \frac{Y^2}{(\log Y)^2}\ll_{\B}
 \frac{\sqrt{Y/a}}{\log Y}
    \left(M_0\log\log Y+\frac{Y^{3/2}}{\log Y}\right).
\]
The last term on the right contributes
$O_{\B}(Y^2/(\sqrt a(\log Y)^2))$, which may be absorbed since
$a\to\infty$. Consequently
\begin{equation}\label{gain}
 M_0\gg_{\B}\frac{Y^{3/2}\sqrt a}{\log Y\log\log Y}
       \gg_{\B}\frac{Y^{3/2}}{\log Y\sqrt{\log\log Y}}.
\end{equation}
Let $Y=c_0\sqrt X$ with $c_0>0$ sufficiently small in terms of $\B$.
Then $n=(w+1)/24$ is a positive integer and
$n_b=(b^2w+1)/24\le X$ for every $b\in\B$. This completes the proof.
\end{proof}

\begin{remark}
If the conclusion of Lemma~\ref{primes} for $\B=\{1\}$ holds for a
power of $4$ satisfying $a\asymp(\log Y\log\log Y)^2$ for each large
$Y$, the first inequality in \eqref{gain} gives $\od(X)\gg X^{3/4}$.
Lemma~\ref{measure} still holds in this range. The bound for the
degree in \eqref{degree} is then too large to justify the application
of the effective Chebotarev density theorem.
\end{remark}

There is a simple difficulty if one keeps $a=4$ or $16$ and only
uses the existence of one suitable summand for each pair of primes.
For primes $3<\ell\le p$ with $\ell p\le T$, $p>a$ and
$\ell+p\equiv a\pmod {24}$, choose the
largest $u\in\U$ with $au^2<p$. The gap between consecutive elements
of $\U$ is at most $4$. Thus $0<p-au^2\le8\sqrt{ap}$.
Every such pair has a candidate $\ell(p-au^2)$ in the set
\[
 \{\ell z:\ell\le\sqrt T\text{ prime},\quad
                    1\le z\le32\sqrt{T/\ell}\}.
\]
This set has size at most
$32\sqrt T\sum_{\ell\le\sqrt T,\ \ell\ {\rm prime}}\ell^{-1/2}
\ll T^{3/4}/\log T$. Hence a set of this size meets all the lists
of candidates. This observation concerns the lists alone and does
not prescribe the parity at the chosen positions.

\section{The parity of $p((Dm^2+1)/24)$}

Let $\D$ be the set of positive square-free integers congruent to
$23$ modulo $24$. For $D\in\D$ and $m\in\U$, put
\[
 N_D(m)=\frac{Dm^2+1}{24},\qquad f_D(m)=p(N_D(m))\pmod2.
\]
Every positive integer $n$ can be written uniquely as $N_D(m)$.
Indeed, we write $24n-1=Dm^2$ with $D$ square-free. Then $(m,6)=1$
and $m^2\equiv1\pmod {24}$. In particular $(N_D(m))_b=N_D(bm)$ for $b\in\U$.

We recall some results of Ono \cite{O}. Let $h=h(-D)$ and let
$C_D(T)$ be the reduction of the Hilbert class polynomial of
discriminant $-D$ modulo $2$. Put
\begin{align*}
 V_D(T)&=T^h C_D((T+1)^4/T),\\
 G_D(T)&=\gcd\big(V_D(T),T^{4h}V_D(1/T)\big),\qquad
 L_D(T)=TG_D'(T),
\end{align*}
where the greatest common divisor is monic. Let $m_{\rm odd}(D)$
and $m_{\rm even}(D)$ be the least $m\in\U$ for which $p(N_D(m))$
is odd and even, respectively. Put
\[
 r_D=2h+1-\deg\big((T+1)L_D+G_D\big).
\]
By Theorems 1 and 6 of \cite{O}, $m_{\rm odd}(D)=2h-\deg L_D\le h$
for all $D\in\D$. If $D$ is prime, then $m_{\rm even}(D)=r_D$. In general, if $\ell$
is the least prime divisor of $D$, then $m_{\rm even}(D)=\min(r_D,\ell)$
when $r_D\ne\ell$, and $m_{\rm even}(D)>\ell$ when $r_D=\ell$.

In $\F_2((q))$ let
\[
 t=q^{-1}\prod_{n=1}^{\infty}
       \left(\frac{1-q^n}{1-q^{3n}}\right)^{12},
 \qquad z=z(q)=t^{-1},\qquad F_D=\frac{L_D(t)}{G_D(t)}.
\]
By Lemmas 4 and 5 of \cite{O}, we have
\begin{equation}\label{ono}
 A_j(D):=[q^j]F_D=
 \sum_{\substack{d\mid j\\ (d,6)=1,\ (j/d,D)=1}} f_D(d)
 \quad(j\ge1),\qquad
 E(q):=\sum_{m\in\U}\sum_{v\ge1}q^{mv}=\frac{z}{1+z}.
\end{equation}
For example, if $5\nmid Dm$ and $m\in\U$, pairing the divisors
$d$ and $5d$ of $5m$ gives
\[
 A_{5m}(D)=\sum_{\substack{d\mid m\\(m/d,D)=1}}
                     \Delta_{\{1,5\}}(Dd^2).
\]
By M\"obius inversion we have
\begin{equation}\label{inversion}
 \Delta_{\{1,5\}}(Dm^2)=
       \sum_{\substack{e\mid m\\(e,D)=1}}\mu(e)A_{5m/e}(D).
\end{equation}
Consequently Corollary~\ref{pair} counts nonzero sums in
\eqref{inversion} with varying $m$. A separate estimate is required
to count those with $m=1$.

Write
\[
 G_D(T)=\sum_{j=0}^{2h}g_jT^{2h-j},\qquad
 P_D(Z)=\sum_{j=0}^{2h}g_jZ^j,\qquad b=g_1.
\]
Here $g_0=1$ and we put $g_j=0$ for $j>2h$. Since $z=q+O(q^5)$
and $F_D=zP_D'(z)/P_D(z)$, we have $f_D(1)=b$.

\begin{proposition}\label{initial}
Let $M$ be a positive integer and put
\[
 H_D(q)=P_D(z(q))\prod_{d\mid D}(1+z(q^d))^b.
\]
Then $f_D(m)=b$ for all $m\in\U$, $m\le M$, if and only if
$[q^j]H_D(q)=0$ for all odd $j\le M$. If $b=0$ or if $M$ is less
than the least prime divisor of $D$, the latter condition is equivalent
to
\begin{equation}\label{initialsimple}
 g_j=b g_{j-1}\qquad(1\le j\le M,\ j\text{ odd}).
\end{equation}
\end{proposition}

\begin{proof}
We have $qz'(q)=z(q)$ in characteristic $2$, and every divisor of
$D$ is odd. By logarithmic differentiation and \eqref{ono},
\[
 \frac{qH_D'(q)}{H_D(q)}=F_D+b\sum_{d\mid D}E(q^d).
\]
Since $D$ is square-free, the number of divisors of $(D,v)$ is odd
if and only if $(D,v)=1$. Thus for every $j\ge1$,
\begin{equation}\label{tri}
 [q^j]\frac{qH_D'}{H_D}
   =\sum_{\substack{m\mid j\\(m,6)=1,\ (j/m,D)=1}}(f_D(m)+b).
\end{equation}
The right hand side vanishes for all $j\le M$ if $f_D(m)=b$
for all admissible $m\le M$. Conversely, taking $j$ successively in
$\U$, the term with $m=j$ proves the reverse implication by induction.
Since $H_D(0)=1$, the left hand side vanishes through degree $M$
exactly when the odd coefficients of $H_D$ through degree $M$ vanish.

Under either additional assumption,
$H_D(q)\equiv P_D(z)(1+z)^b\pmod {q^{M+1}}$.
An even power of $z$ contains only even powers of $q$, and $z^j$
starts with $q^j$. Hence the least odd degree with nonzero coefficient
in $P_D(Z)(1+Z)^b$ is unchanged by substituting $Z=z(q)$. This gives
\eqref{initialsimple}.
\end{proof}

\begin{corollary}\label{five}
Let $B_5=g_5+b g_4$, $B_7=g_7+b g_6$ and
$\epsilon_r=\ind_{r\mid D}$. Then in $\F_2$ we have
\begin{align*}
 f_D(5)+f_D(1)&=B_5+b\epsilon_5,\\
 f_D(7)+f_D(1)&=B_7+(g_2+b)B_5+b\epsilon_7.
\end{align*}
If $(D,35)=1$, then $p(N_D(1)),p(N_D(5)),p(N_D(7))$ assume both
parities if and only if $(B_5,B_7)\ne(0,0)$.
\end{corollary}

\begin{proof}
By Proposition~\ref{initial} with $M=3$, $g_3=b g_2$. Put
$h_j=[q^j]H_D$. Since $z=q+q^5+O(q^9)$, we find that
\[
 h_1=h_3=0,\quad h_2=g_2+b,\quad h_5=B_5+b\epsilon_5,\quad
 h_7=B_7+b\epsilon_5 h_2+b\epsilon_7.
\]
The coefficients of $q^5$ and $q^7$ in $qH_D'/H_D$ are $h_5$ and
$h_7+h_2h_5$, respectively. The result follows from \eqref{tri}.
\end{proof}

There is also a simple expression for $B_5$ in terms of the roots of
$G_D$. By Proposition 3 of \cite{O}, write
\[
 G_D(T)=\prod_{i=1}^h(T-\alpha_i)(T-\alpha_i^{-1}),\qquad
 x_i=\alpha_i+\alpha_i^{-1}.
\]
Then $F_D=\sum_{j\ge1}S_jz^j$ with
$S_j=\sum_i(\alpha_i^j+\alpha_i^{-j})$. By \eqref{ono},
$A_3(D)=A_1(D)$, so $S_3=S_1$ and $\sum_i x_i^3=0$. Therefore
\[
 B_5=A_5(D)=S_5+S_1=\sum_{i=1}^h(x_i^5+x_i^3)=\sum_{i=1}^h x_i^5.
\]
Here the first equality follows from \eqref{ono} and
Corollary~\ref{five}, including the case $5\mid D$.

\begin{example}
By \cite[Section 4.1]{O} we have
\[
 G_{23}(T)=\sum_{i=0}^6 T^i,\qquad
 G_{47}(T)=T^{10}+T^6+T^5+T^4+1.
\]
For $D=23$ we obtain $(B_5,B_7)=(0,1)$. Indeed,
$p(1)=1$, $p(24)=1575$ and $p(47)=124754$.
For $D=47$ we obtain $B_5=1$, giving the example in the introduction.
For $D=95$, Ono found $r_D=5$ and $m_{\rm even}(D)=13$.
Here $b=B_5=1$ and $5\mid D$, so the two terms in the first formula
of Corollary~\ref{five} cancel.
\end{example}

\begin{proposition}\label{density}
Let $\rho$ denote either even or odd. The following statements hold.
\begin{enumerate}
\item If, for some fixed $c>0$ and every sufficiently large $Z$, there
are $\gg Z$ integers $D\in\D\cap[Z,2Z]$ with
$m_\rho(D)\le cZ^{1/6}$, then $N_\rho(X)\gg X^{3/4}$.
\item We have $N_\rho(X)\gg X$ if and only if there is a fixed
positive integer $M$ such that
\[
 \#\{D\in\D:D\le Z,\ m_\rho(D)\le M\}\gg Z.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Different $D$ give different indices. The first assertion follows by
taking $Z=c_1X^{3/4}$ with $c_1$
sufficiently small, since $Dm_\rho(D)^2\le2c^2 Z^{4/3}$.
For the sufficiency in the second assertion, take
$Z=(24X-1)/M^2$. Conversely, the number of positive $n\le X$ with
$m>M$ is bounded by
\[
 24X\sum_{m>M}\frac1{m^2}\le\frac{24X}{M}.
\]
If $N_\rho(X)\gg X$, choose $M$ sufficiently large. Among the
remaining integers each $D$ occurs at most $M$ times. Taking
$X=(Z+1)/24$ proves the necessity.
\end{proof}

In particular, by Corollary~\ref{five}, it would suffice for both
lower bounds of order $X^{3/4}$ to show that $g_5+g_1g_4=1$ for
$\gg Z^{3/4}$ integers $D\in\D$, $D\le Z$, $5\nmid D$. For each such
$D$ one can take $m=1$ and $5$, with $Z=(24X-1)/25$. A lower bound
of order $Z$ for this count would give positive lower density for
both parities.

\section*{Acknowledgement}
ChatGPT assisted with the mathematical arguments, the preparation
of the manuscript and the finite computations.

\end{document}